\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx,microtype,xurl}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={The Poonen-Voloch (2010) Conjecture Proven over Global Function Fields},
  pdfauthor={Dave Goel}
}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Stab}{Stab}

\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ol}{\overline}
\newcommand{\wh}{\widehat}

\title[The Poonen--Voloch (2010) Conjecture over Global Function Fields]{The Poonen--Voloch (2010) Conjecture Proven over Global Function Fields}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25454768}{December 20, 2026, 14:54 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ZERMA.CYQMC}{mathpreprints.org/ZERMA.CYQMC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $K$ be a global function field with constant field of order $q$.
For every closed subscheme $X$ of a torsor $T$ under an abelian variety
over $K$, we prove that the Brauer--Manin set of $X$ equals the adelic
closure of $X(K)$ and is cut out by $\Br T$ alone.
This settles the Poonen--Voloch conjecture over global function fields,
including mixtures of constant and varying factors.
We also prove a density dichotomy: every point of $T(\A_K)^{\Br T}\setminus\ol{X(K)}$
misses $X(K_v)$ at $\ge c\,q^n/n$ places $v$ of degree $n$, for some $c>0$,
$d\ge 1$, and all large multiples $n$ of $d$.
Thus local membership on a set of places of upper Dirichlet density one suffices.
For a constant ambient variety, a positive proportion of degree-$n$ places along
a sequence eventually divisible by every positive integer suffices.
Tate--Shafarevich finiteness \cite{Div} enters only in passing to the
Brauer--Manin set.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}%
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/ZERMA.CYQMC}{mathpreprints.org/ZERMA.CYQMC} and \href{https://github.com/david44hello/paper_poonen-voloch-conjecture-global-function-fields/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 14:54 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25454768}{doi:10.5281/zenodo.25454768} (latest \href{https://doi.org/10.5281/zenodo.25454767}{25454767}) \textperiodcentered{} \href{https://github.com/david44hello/paper_poonen-voloch-conjecture-global-function-fields/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 19:09 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25460241}{doi:10.5281/zenodo.25460241} \textperiodcentered{} \href{https://github.com/david44hello/paper_poonen-voloch-conjecture-global-function-fields/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://hexagonmath.org/2612.05104}{Hexagon 2612.05104}
\item \textbf{2026-12-22, 15:29 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25529795}{doi:10.5281/zenodo.25529795} \textperiodcentered{} \href{https://github.com/david44hello/paper_poonen-voloch-conjecture-global-function-fields/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://mathpreprints.org/ZERMA.CYQMC/mv3/}{mv3}
\item \textbf{\detokenize{[var_release_utc]} UTC} --- v4: \href{https://doi.org/10.5281/zenodo.[var_zenodo_id]}{doi:10.5281/zenodo.\detokenize{[var_zenodo_id]}} \textperiodcentered{} \href{https://github.com/david44hello/paper_poonen-voloch-conjecture-global-function-fields/tree/v4}{GitHub v4}
\end{itemize}}%
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_poonen-voloch-conjecture-global-function-fields/tree/v3/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). Of 21 checked statements, five are general auxiliary lemmas, two are consistency witnesses, and 14 are conditional deductions (covering Theorem~1.1, Corollary~1.2, the constant-ambient corollary, Lemmas~2.1, 4.2, and~4.3, Proposition~3.1, Theorem~4.1, and six source-level companions) proved from cited results, standard facts, and parts of this paper's own arguments (including interpolation, constant descent, avoidance, product-cover, and splitting steps in \texttt{PoonenVoloch/Defs/}) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). General geometric instances and their applicability to the paper's setting are not formalized in Lean.}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Given a compatible family of local points on a projective variety over a global
field, we want to know when it can be approximated by global rational points.
Because local solvability at every completion does not force a global point, we
impose the Brauer--Manin reciprocity condition.
For curves over number fields, Scharaschkin~\cite{Sch99} and
Skorobogatov~\cite[\S6.2, p.~133]{Sko01} asked whether this condition accounts
for every failure of the Hasse principle and weak approximation, and
Stoll~\cite[Question~3.12]{Sto07} posed the matching adelic Mordell--Lang
question for subvarieties of abelian varieties.
Over a function field $K$ of characteristic $p$, Poonen and Voloch~\cite[Conjecture~C]{PV} conjectured
that for every closed subscheme $X$ of an abelian variety $A/K$,
\[
 \ol{X(K)} = X(\A_K)\cap\ol{A(K)},
\]
and that over global function fields this closure coincides with the
Brauer--Manin set $X(\A_K)^{\Br X}$.
We must in general take the topological closure $\ol{X(K)}$ rather than $X(K)$
itself: on a constant variety over a global function field $K$, suitable
Frobenius powers of a nonconstant $K$-rational point can converge adelically to
a tuple that is not the diagonal image of any $K$-point.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_scope_timeline.pdf}
\caption{Scope of earlier results and Theorem~\ref{thm:main} for
Poonen--Voloch Conjecture~C over global function fields, indexed by the
geometry of $X\subset T$ and the isotrivial dimension fraction
$\theta=\dim A_{\mathrm{iso}}/\dim A$ (for $\dim A\ge 1$, where
$A_{\mathrm{iso}}\subset A$ is the maximal abelian subvariety geometrically
isogenous to a constant abelian variety).
\textup{(a)}~Poonen--Voloch~\cite{PV} treated the coset-free case at
$\theta=0$ under finiteness of $A(K^{\mathrm{sep}})[p^\infty]$.
\textup{(b)}~Creutz--Voloch~\cite{CV26} and our earlier paper~\cite{Goel} settled all smooth
curves of genus $g\ge 2$, while Creutz~\cite{Creutz} settled all closed
subschemes at $\theta=0$.
\textup{(c)}~This paper proves Theorems~\ref{thm:main} and~\ref{thm:closure}
for every closed subscheme $X\subset T$ of every torsor $T$ across the full
mixed and isotrivial range $0\le\theta\le 1$, together with the $c\,q^n/n$
density dichotomy of Corollary~\ref{cor:density}.}
\label{fig:scope}
\end{figure}

Let $K$ be the function field of a smooth projective geometrically integral
curve $D$ over $\F_q$.
Its places $v$ are the closed points of $D$, with degree
$\deg v=[\kappa(v):\F_q]$, and we write $K_v$ for the completion at $v$.
For a proper $K$-scheme $V$, we endow $V(\A_K)=\prod_v V(K_v)$ with the
product topology, write $\ol{V(K)}$ for the closure of the diagonal image of
$V(K)$, and let $\Br V$ denote the torsion cohomological Brauer group.
The Brauer--Manin set is
\[
 V(\A_K)^{\Br V}
 = \Bigl\{(x_v)\in V(\A_K) : \sum_v \operatorname{inv}_v(\alpha(x_v)) = 0
   \text{ for every }\alpha\in\Br V\Bigr\}.
\]

\begin{theorem}\label{thm:main}
Let $T$ be a torsor under an abelian variety $A/K$ and let $X\subset T$ be a
closed subscheme. Then
\begin{equation}\label{eq:main}
 \ol{X(K)} = X(\A_K)^{\Br X}
 = X(\A_K)\cap T(\A_K)^{\Br T}
 = X(\A_K)\cap\ol{T(K)} .
\end{equation}
Moreover, for each $x=(x_v)\in T(\A_K)^{\Br T}\setminus\ol{X(K)}$ there exist
$c>0$ and $d\ge 1$ such that for every sufficiently large multiple $n$ of $d$,
\begin{equation}\label{eq:many}
 \#\{v:\deg v=n,\ x_v\notin X(K_v)\}\ge c\,q^n/n .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:density}
If $x\in T(\A_K)^{\Br T}$ lies on $X$ at a set of places of upper Dirichlet
density one, then $x\in\ol{X(K)}$. Moreover, for any such set of places
$\Omega$, the intersection of $\prod_{v\in\Omega}X(K_v)$ with the closure of
$T(K)$ in $\prod_{v\in\Omega}T(K_v)$ equals the closure of $X(K)$ in
$\prod_{v\in\Omega}T(K_v)$.
\end{corollary}

Every abelian variety $A/K$ admits a
$K$-isogeny $B\times C\to A$ where $B$ becomes constant over a finite extension
of $K$ and $C$ is \emph{varying} (\emph{geometrically traceless}), meaning that
$C$ admits no nonzero geometric homomorphism from a constant abelian variety.
We write $A_{\mathrm{iso}}\subset A$ for the image of $B$ (the maximal abelian
subvariety of $A$ geometrically isogenous to a constant abelian variety), and
when $\dim A\ge 1$ we set $\theta=\dim A_{\mathrm{iso}}/\dim A$ (the
zero-dimensional case is trivial).
Earlier results treated smooth curves and subvarieties of purely varying ambient
varieties ($\theta=0$), so higher-dimensional subvarieties in isotrivial and
mixed ambient varieties ($0<\theta\le 1$) remained open.
Figure~\ref{fig:scope} and Table~\ref{tab:comparison} summarize the prior work.
Poonen and Voloch~\cite[Theorems~B and~D]{PV} proved the coset-free case at
$\theta=0$ under finiteness of $A(K^{\mathrm{sep}})[p^\infty]$, and
Creutz~\cite[Theorems~1.1--1.3]{Creutz} later settled all closed subschemes
$X\subset A$ at $\theta=0$.
For smooth curves of genus $g\ge 2$, Creutz and Voloch~\cite{CV26} settled the
nonisotrivial case and our earlier paper~\cite[Theorem~A]{Goel} settled the
constant and isotrivial cases.

In Theorem~\ref{thm:main} and Corollary~\ref{cor:density}, we resolve
\cite[Conjecture~C]{PV} over global function fields for every closed subscheme
$X\subset T$ of every torsor $T$, with no restriction on dimension or on how
constant and varying factors mix, and we show that $\Br T$ alone cuts out
$\ol{X(K)}$.
As noted in the abstract, passing from $\ol{T(K)}$ to $T(\A_K)^{\Br T}$ uses
the finiteness of the Tate--Shafarevich group of $A/K$ \cite[Theorem~1.2]{Div}
via \cite[Theorem~6.4]{Creutz}, while our adelic closure theorem
(Theorem~\ref{thm:closure}) does not depend on that input.
Throughout, local membership means exact points in $X(K_v)$, including at
places of bad reduction. We discuss the residue-field question of
\cite[Remark~3.20]{PV} in Section~\ref{sec:discussion}.

\begin{table}[t]
\centering
\caption{Comparison of Brauer--Manin and adelic closure results for closed
subschemes $X\subset T$ over a global function field $K=\F_q(D)$ (with
$\theta=\dim A_{\mathrm{iso}}/\dim A$ for $\dim A\ge 1$).}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Reference & Ambient & Subscheme $X$ & $p$-torsion & Local membership hypothesis \\
\midrule
Poonen--Voloch \cite{PV} & $\theta=0$ ($A$) & Coset-free & Finite $A(K^{\mathrm{sep}})[p^\infty]$ & Dirichlet density $1$ \\
Creutz--Voloch \cite{CV26} & Any $A$ & Nonisotrivial curves $g\ge 2$ & Arbitrary & Every place \\
Earlier work \cite{Goel} & Any $A$ & All curves $g\ge 2$ & Arbitrary & Every place (const.: $\eta>0$) \\
Creutz \cite{Creutz} & $\theta=0$ ($A$) & All closed $X\subset A$ & Arbitrary & Every place \\
\textbf{This paper} & \textbf{All $A,T$} & \textbf{All closed $X\subset T$} & \textbf{Arbitrary} & \textbf{Upper density $1$ (const.: $\eta>0$)} \\
\bottomrule
\end{tabular}
\end{table}

To see why $\ol{X(K)}$ strictly contains $X(K)$ already on a constant curve
\cite[Remark~1.3]{PV}, take $K=\F_q(D)$ and apply factorial Frobenius powers
$F^{j!}$ to the generic point $P_{\mathrm{gen}}\in D(K)$.
At each place $v$, once $\deg v\mid j!$, the residue field $\kappa(v)$ stays
fixed while the valuation of every nonconstant Taylor term tends to infinity.
Hence
\[
 \lim_{j\to\infty} F^{j!}(P_{\mathrm{gen}}) = (\tilde{P}_v)_v \in \ol{D(K)}
\]
converges locally to the constant Teichm\"uller lift $\tilde{P}_v$ of the
residue point at $v$.
No single $K$-point of $D$ equals $(\tilde{P}_v)_v$, since a morphism with a
constant germ at even one place is constant, whereas the $\tilde{P}_v$ lie in
distinct residue orbits at distinct places.

\subsection{Conceptual roadmap and density dichotomy}\label{subsec:strategy}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_density_dichotomy.pdf}
\caption{Failing-place fraction
$\mu_n(x)=\#\{v:\deg v=n,\ x_v\notin X(K_v)\}/\#\{v:\deg v=n\}$ along a
divisible sequence of degrees.
\textup{(a)}~For a general mixed or varying torsor $T$, Theorem~\ref{thm:main}
excludes any $x\in T(\A_K)^{\Br T}\setminus\ol{X(K)}$ with $\mu_n(x)\to 0$
along a divisible sequence: every such point satisfies $\mu_n(x)\ge c$ for some
$c>0$ and all sufficiently large multiples $n$ of some $d\ge 1$.
\textup{(b)}~When the ambient abelian variety $A_0$ is constant over $K$,
Proposition~\ref{prop:constant} gives a sufficient condition for membership in
$\ol{X(K)}$ from any positive hit proportion $\eta>0$, forcing $\mu_n(x)\to 1$
along divisible sequences whenever $x\notin\ol{X(K)}$.}
\label{fig:density}
\end{figure}

In the mixed case $0<\theta<1$, we cannot treat the constant and varying
factors separately.
Using a rational translation and quasi-inverse of a $K$-isogeny
$B\times C\to A$ (with $B$ isotrivial and $C$ varying), the inverse-image locus
in $B\times C$ can couple the two coordinates.
Passing to a finite cover splitting $B$ after dropping to a positive hit
proportion can lose a positive fraction of those hits.
We instead carry out this reduction to $B\times C$ first, and while the missed
geometric points still number $o(q^n)$, we cover all hits over a finite Galois
splitting field $L/K$ by finitely many products $Y_i\times(c_i+H_i)$
($Y_i\subset B_L$ closed, $c_i\in C(L)$, $H_i\subset C_L$ an abelian
subvariety).
Next we use geometric Galois elements to avoid every incompatible coset
$c_i+H_i$ at once on a positive proportion of places in an arithmetic
progression of degrees.
Along a divisible subsequence, one compatible piece $Y_i$ retains a positive
hit proportion, giving global approximations on $B$ that we recombine with $C$.

Write $\wh{B(K)}=\varprojlim_m B(K)/mB(K)$ for the profinite completion.
We develop the ingredients in dependency order across Sections~\ref{sec:interpolation}--\ref{sec:mixed}.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Finite-field interpolation with degree control}
(Section~\ref{sec:interpolation}). For a constant abelian variety $E/k$ over
$k=\F_q$ with $k_n=\F_{q^n}$, we prove Lemma~\ref{lem:interp}, which builds
morphisms $f_n:D\to Z$ into a higher-dimensional constant subvariety
$Z\subset E$ from tuples of Frobenius differences. Because we control both
$\deg f_n=o(q^n)$ and a uniform finite error subgroup $G\subset E(\ol k)$
bounding the discrepancy on $D(k_n)$ before the final Frobenius twist, we can
perform Galois descent even when infinitely many maps $D\to Z$ exist up to
Frobenius.
\item \emph{Isotrivial descent from a positive hit proportion}
(Section~\ref{sec:constant}). We prove Proposition~\ref{prop:constant}: if $B$
becomes constant over a finite Galois cover $L/K$ and $Y\subset B_L$ is a
closed subvariety, then a positive proportion of local hits over $L$ along a
divisible sequence already puts $u\in\wh{B(K)}$ in the closure of
$B(K)\cap Y(L)$ inside $\wh{B(K)}$. When $A$ is already constant over $K$, we
apply Proposition~\ref{prop:constant} with $L=K$ and $Y=X$ after choosing an
origin, and the Weil bound converts a positive proportion of degree-$n$ places
into a positive proportion of geometric points (Figure~\ref{fig:density}(b)).
Over a nontrivial splitting cover $L/K$, we must count the positive proportion
upstairs over $L$, because a positive fraction on the base curve can disappear
after base change.
\item \emph{Mixed factors and simultaneous geometric avoidance}
(Section~\ref{sec:mixed}). We lift to $B\times C$ and use R\"ossler's
exceptional schemes together with Pink--R\"ossler structure theory
(Lemma~\ref{lem:productcover}) to find finitely many products
$Y_i\times(c_i+H_i)$. We then avoid all incompatible varying cosets at once
with geometric Kummer cocycles (Lemma~\ref{lem:avoidance}), pass to a divisible
subsequence to pick one compatible product with a positive hit proportion,
apply Proposition~\ref{prop:constant}, and lift the varying coordinate in the
profinite completion.
\end{enumerate}
We place three self-contained technical lemmas in Appendix~\ref{app:aux}: the
continuity of the Brauer pairing on singular subschemes, the generic
invertibility of the difference map with recursive exponent selection, and a
direct jet-scheme check for exceptional loci.

\subsection{From local failures to approximation}\label{subsec:local-failures}

For a finitely generated abelian group $M$, we write
\[
 \wh M = \varprojlim_m M/mM
\]
for its profinite completion over divisibility.
By the Mordell--Weil theorem and \cite[Proposition~4.1]{PV}, we identify
$\wh{A(K)}$ with the compact subgroup $\ol{A(K)}\subset A(\A_K)$, functorially
under finite field extensions.
We call a sequence of positive integers \emph{divisible} if it tends to
infinity and every fixed positive integer divides all sufficiently late terms.
For $P\in D(\F_{q^n})$, let $v(P)$ be the closed point beneath $P$.

In Section~\ref{sec:mixed} we prove Theorem~\ref{thm:closure} directly in
$\wh{A(K)}$: a tuple $x\in\wh{A(K)}$ lies in $\ol{X(K)}$ whenever the number of
$P\in D(\F_{q^n})$ with $x_{v(P)}\notin X(K_{v(P)})$ is $o(q^n)$ along a
divisible sequence.
We now deduce Theorem~\ref{thm:main} and Corollary~\ref{cor:density} from
Theorem~\ref{thm:closure}.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:closure}]
We begin with the ambient equality
\[
 T(\A_K)^{\Br T} = \ol{T(K)},
\]
which follows from \cite[Theorem~6.4]{Creutz} together with the finiteness of
the Tate--Shafarevich group of $A/K$, including its $p$-primary part
\cite[Theorem~1.2]{Div}.
Every place of $K$ is nonarchimedean, so passing to connected components leaves
adelic points unchanged.
If $T(\A_K)^{\Br T}$ is empty, then \eqref{eq:main} and \eqref{eq:many} hold
vacuously.
Otherwise $T$ has a $K$-point, and translating by it reduces us to $T=A$.

Take $x\in A(\A_K)^{\Br A}=\wh{A(K)}$ and suppose \eqref{eq:many} fails.
For each $j\ge 1$, we can pick a successively larger multiple $n$ of $j!$ with
fewer than $q^n/(jn)$ degree-$n$ places where $x_v\notin X(K_v)$.
Each such place contributes $n$ points of $D(\F_{q^n})$, while points of
$D(\F_{q^n})$ lying over places of strictly smaller degree contribute at most
\[
 \sum_{r\le n/2} \#D(\F_{q^r}) = O(q^{n/2})
\]
by the Weil bound \cite[Theorem~11.1]{MilneJV}.
Thus fewer than $q^n/j + O(q^{n/2})=o(q^n)$ points of $D(\F_{q^n})$ miss $X$,
so Theorem~\ref{thm:closure} yields $x\in\ol{X(K)}$.
In particular, every point of $X(\A_K)\cap T(\A_K)^{\Br T}$ belongs to
$\ol{X(K)}$.

For the remaining inclusions in \eqref{eq:main}, restricting Brauer classes
from $T$ to $X$ gives $X(\A_K)^{\Br X}\subset X(\A_K)\cap T(\A_K)^{\Br T}$.
By reciprocity, $X(K)\subset X(\A_K)^{\Br X}$, and Lemma~\ref{lem:br-cont} in
Appendix~\ref{app:aux} establishes continuity of the Brauer pairing on
$X(\A_K)$ even when $X$ is singular, yielding $\ol{X(K)}\subset
X(\A_K)^{\Br X}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:density}]
For $s>1$, we normalize $\sum_{v\in\Sigma} q^{-s\deg v}$ by the sum over all
places $v$ of $D$ and take upper or lower limits as $s\downarrow 1$.
By the Weil point count used above, the denominator satisfies
\[
 \sum_v q^{-s\deg v} = -\log(1-q^{1-s}) + O(1) \qquad (s\downarrow 1).
\]
If $x\notin\ol{X(K)}$, then the failing places in \eqref{eq:many} contribute at
least
\[
 \sum_{m\ge m_0} \frac{c\,q^{dm}}{dm}\,q^{-sdm}
 = -\frac{c}{d}\log\bigl(1-q^{d(1-s)}\bigr) - O(1).
\]
They therefore have lower Dirichlet density at least $c/d>0$, which proves the
first assertion.
For the second, the image of the compact space $\ol{T(K)}\subset T(\A_K)$ in
$\prod_{v\in\Omega}T(K_v)$ is closed and contains $T(K)$, so it equals the
closure of $T(K)$ on $\Omega$.
Any tuple in the stated intersection thus lifts to a point of
$\ol{T(K)}=T(\A_K)^{\Br T}$ covered by the first assertion.
The reverse inclusion is immediate from closedness.
\end{proof}

\section{Interpolation on a constant subvariety}\label{sec:interpolation}

Set $k=\F_q$ and $k_n=\F_{q^n}$, and let $D/k$ be a smooth projective
geometrically integral curve.
Write $F$ for $q$-power Frobenius on a $k$-variety.
We measure degrees of maps from $D$ to an abelian variety by a fixed symmetric
very ample line bundle $\mathcal L$, with constant maps having degree zero.

The idea is direct.
Let $E/k$ be a constant abelian variety and let $Z\subset E$ be a geometrically
integral closed subvariety with trivial scheme-theoretic translation stabilizer.
For a suitable $m\ge 2$, the pairwise-difference map on $Z^m$ is generically
invertible onto its image $W\subset E^{m-1}$.
For $\psi:D(\ol k)\to E(\ol k)$ satisfying Lemma~\ref{lem:interp} (including a
positive-proportion hit set in $Z$ along a divisible sequence), we apply this
to $m$ chosen Frobenius translates of $\psi$.
Put $Q=q^n$. By the pigeonhole principle in the compact torus attached to
$\Lambda=\Hom_k(J,E)$ (with $J$ the Jacobian of $D$), we find a small-degree
morphism $\beta:D\to E^{m-1}$ matching these differences on $D(k_n)$.
Each pulled-back defining equation of $W$ has more distinct zeros on $D$ than
its line-bundle degree, so it vanishes identically and $\beta$ factors through
$W$.
Inverting the difference map along a subsequence yields small-degree
$k$-morphisms $f_n:D\to Z$, integers $0\le e_n\le n/2$, and a fixed finite
subgroup $G\subset E(\ol k)$ with $f_n(P)-F^{e_n}\psi(P)\in G$ for all
$P\in D(k_n)$ (and eventual exact agreement at each fixed geometric point).
Both $\deg f_n=o(Q)$ and the uniform error group $G$ will be needed for Galois
descent in Section~\ref{sec:constant}.

\begin{lemma}\label{lem:interp}
Let $E/k$ be an abelian variety, and let $Z\subset E$ be a geometrically
integral closed subvariety with trivial scheme-theoretic translation
stabilizer. Suppose $\psi:D(\ol k)\to E(\ol k)$ is a pointwise limit of
$k$-morphisms $D\to E$, meaning eventual equality at every fixed geometric
point. Along a divisible sequence of integers $n$, write $Q=q^n$. Suppose that
for some $\eta>0$ there exist subsets $S_n\subset D(k_n)$ satisfying
\[
 |S_n|\ge\eta Q,\qquad \psi(S_n)\subset Z,\qquad
 \#\{P\in S_n:\psi(P)\in Z'\}=o(Q)
\]
for every fixed proper closed subset $Z'\subset Z_{\ol k}$. Then
$\psi(D(\ol k))\subset Z(\ol k)$. Moreover, along a subsequence there exist
$k$-morphisms $f_n:D\to Z$ of degree $o(Q)$ in $E$, integers $0\le e_n\le n/2$,
and a fixed finite subgroup $G\subset E(\ol k)$ such that
\begin{align}
 f_n(P)-F^{e_n}\psi(P)&\in G && (P\in D(k_n)),\label{eq:finiteerror}\\
 f_n(P)&=F^{e_n}\psi(P) &&\text{eventually for every fixed }P\in D(\ol k).
 \label{eq:fixederror}
\end{align}
\end{lemma}

The curve proof in \cite[\S\S2--4]{Goel} used three points and finiteness of
maps to a hyperbolic curve up to Frobenius.
Here we use longer difference tuples and allow the reconstructed morphisms
$f_n$ to vary freely.

\subsection{Reconstruction with small degree}\label{subsec:reconstruction}

When $\dim Z=0$, geometric integrality forces $Z$ to be a single $k$-rational
point; the difference morphism below has a one-point source and image, and the
finite-error argument in Subsection~\ref{subsec:fixed-points} applies directly.
In general, Lemma~\ref{lem:diff-exp} in Appendix~\ref{app:aux} provides an
integer $m\ge 2$ such that the difference morphism
\[
 \delta:Z^m\longrightarrow E^{m-1},\qquad
 (z_1,\ldots,z_m)\longmapsto(z_2-z_1,\ldots,z_m-z_1)
\]
is an isomorphism over a nonempty open subset $W^0$ of its reduced image $W$,
and shows that for any $N\ge m$ there exist exponents $0\le a_1<\cdots<a_N$
such that every increasing $m$-subtuple satisfies
\[
 (F^{a_{i_1}}z,\ldots,F^{a_{i_m}}z)\in\delta^{-1}(W^0)
 \qquad\text{for generic }z\in Z,
\]
with exceptional locus a fixed proper closed subset of $Z_{\ol k}$ (allowing
singular $Z$).

Let $J$ be the Jacobian of $D$.
By the Weil bounds over consecutive large extensions of $k$ and pushforward of
points, we obtain a $k$-rational divisor of degree one on $D$, which defines an
Abel map $i:D\to J$.
If $D$ has genus zero, every morphism $D\to E$ is constant by
\cite[Corollary~3.8]{MilneAV} over $\ol k$.
Then $\psi$ is constant with value in $Z(k)$, and constant maps $f_n$ with
$e_n=0$ suffice.

Assume now that $D$ has genus $g>0$.
Every $k$-morphism $D\to E$ writes uniquely as $\lambda\circ i+b$ with
$\lambda\in\Lambda=\Hom_k(J,E)$ and $b\in E(k)$, as we see from the Jacobian
universal property \cite[Proposition~6.1]{MilneJV} over a geometric base point
and descent by uniqueness.
Since differences of geometric points of $D$ generate $J(\ol k)$, both the
linear and translation parts of the approximating morphisms eventually agree on
each element of $J(\ol k)$.
We obtain
\[
 \psi = u\circ i + b, \qquad u:J(\ol k)\longrightarrow E(\ol k),
\]
where $u$ is a group homomorphism commuting with $F$.
For each $n$, a single $\lambda_n\in\Lambda$ agrees with $u$ on the finite
group $J(k_n)$.

As in \cite[\S3.1]{Goel}, we define a quadratic form on $\Lambda$ by
\[
 \|\lambda\|^2 = \deg(\lambda\circ i)^*\mathcal L.
\]
The group $\Lambda$ is free of finite rank, and the theorem of the cube yields
the parallelogram identity \cite[Theorem~12.5 and Corollary~6.4]{MilneAV}.
Thus $\|\cdot\|$ extends to a Euclidean norm on
$V=\Lambda\otimes_{\Z}\mathbb R$: it is positive on nonzero rational vectors
since $i(D)$ generates $J$, and a singular rational matrix would have a
rational null vector.
Postcomposition by $F$ induces an operator $T$ on $V$ satisfying
\[
 \|Tx\| = \sqrt{q}\,\|x\|
\]
since $F^*\mathcal L\simeq\mathcal L^{\otimes q}$.
In particular, $T^n-1$ is invertible on $V$.

Fix $\epsilon>0$.
Cover the compact torus $V/\Lambda$ by the images of $s$ open balls of diameter
$\epsilon$, and take $N=(m-1)s+1$ exponents $0\le a_1<\cdots<a_N$ from
Lemma~\ref{lem:diff-exp}.
By the pigeonhole principle, among the $N$ classes
\[
 (T^n-1)^{-1}T^{a_r}\lambda_n \bmod\Lambda \qquad (1\le r\le N),
\]
some $m$ lie inside one ball.
Write their exponents as $b_1<\cdots<b_m$.
Subtracting representatives in that ball and applying $T^n-1$ yields
$\alpha_j,\gamma_j\in\Lambda$ ($2\le j\le m$) with
\[
 \alpha_j = (T^{b_j}-T^{b_1})\lambda_n - (T^n-1)\gamma_j, \qquad
 \|\alpha_j\| \le (\sqrt{Q}+1)\epsilon.
\]
On $D(k_n)$, the morphism $\beta=(\alpha_j\circ i)_{j=2}^m:D\to E^{m-1}$
matches $(F^{b_j}\psi-F^{b_1}\psi)_{j=2}^m$, since each $\gamma_j$ is defined
over $k$ and $b\in E(k)$ is fixed by $F$.
In the product embedding on $E^{m-1}$, its degree satisfies
\[
 \deg\beta \le 4(m-1)Q\epsilon^2.
\]

Fix homogeneous equations of degrees at most $h\ge 1$ cutting out $W$ in this
embedding.
Whenever $4h(m-1)\epsilon^2<\eta$, the morphism $\beta$ must factor through
$W$.
Otherwise some nonzero pulled-back section would vanish at all $\ge\eta Q$
points of $S_n$ while having degree below $\eta Q$.
For fixed $\epsilon$ and large $n$, all but $o(Q)$ points of $S_n$ avoid the
exceptional closed subset of $(a_1,\ldots,a_N)$, and at all remaining hits
$\beta$ lands in $W^0$.
The first coordinate of $\delta^{-1}\circ\beta$ therefore defines a rational
map extending, by smoothness of $D$ and properness of $Z$, to a $k$-morphism
$f_n:D\to Z$ satisfying $f_n(P)=F^{b_1}\psi(P)$ at every non-exceptional hit.
Moreover,
\[
 \deg f_n \le C\deg\beta
\]
for a constant $C$ depending only on $Z$ and $W^0$.
Locally on $W^0$, the first coordinate of $\delta^{-1}$ is represented by
tuples of homogeneous forms of equal degree in the ambient coordinates.
We take a finite cover of $W^0$ by such tuples, pick one defined at the generic
image of $\beta$, and remove its common zero divisor on $D$.

Now let $\epsilon\to 0$.
At each step, we select a successively later index $n$ in our divisible
sequence so that at least $\eta Q/2$ agreements persist and $a_N\le n/2$.
We obtain a subsequence with $\deg f_n=o(Q)$ and $e_n=b_1\le n/2$.

\subsection{Controlling every fixed point}\label{subsec:fixed-points}

Write $f_n=v_n\circ i+d_n$ with $v_n\in\Lambda$ and $d_n\in E(k)$.
On the agreement set $A_n\subset S_n$ of size at least $\eta Q/2$, the
homomorphism
\[
 w_n = v_n - F^{e_n}u : J(k_n)\longrightarrow E(k_n)
\]
sends every $i(P)$ ($P\in A_n$) to $b-d_n$.
As in \cite[\S4.1, (10)]{Goel}, the cardinality $|w_n(J(k_n))|$ is bounded
independently of $n$.
To see this, we choose $g$ distinct points $P_1,\ldots,P_g\in A_n$ sequentially
so that each imposes a fresh linear condition on regular differentials of $D$.
At each step, a nonzero remaining differential has at most $2g-2$ zeros, and we
omit the points already chosen, leaving $\gg Q^g$ ordered $g$-tuples.
Riemann--Roch gives $h^0(P_1+\cdots+P_g)=1$, so the divisor class determines
the tuple up to permutation.
The sums $\sum_{r=1}^g i(P_r)$ therefore yield $\gg Q^g$ distinct elements in
one fiber of $w_n$.
Since $|J(k_n)|\le(\sqrt{Q}+1)^{2g}$ by \cite[Theorem~19.1]{MilneAV}, the
image size $|w_n(J(k_n))|$ stays uniformly bounded in $n$.

Hence one fixed integer $R\ge 1$ kills every image $w_n(J(k_n))$.
We thus obtain \eqref{eq:finiteerror} with $G=E[R](\ol k)$.
For any fixed $x\in J(\ol k)$, multiplication by $R$ is surjective on
$J(\ol k)$ \cite[Theorem~8.2]{MilneAV}, so we write $x=Ry$.
Once $n$ is large enough that $y\in J(k_n)$, we have
\[
 w_n(x) = R\,w_n(y) = 0.
\]
Pass to a further subsequence along which $d_n-b=c\in E(k)$ is constant.
Then $f_n(P)=F^{e_n}\psi(P)+c$ holds eventually for every fixed $P\in D(\ol k)$.
Since $f_n(P)\in Z$ and $F^{e_n}$ preserves $Z(\ol k)$ in both directions, we
get $\psi(P)+c\in Z(\ol k)$ for all $P\in D(\ol k)$.
The hit values are Zariski dense in $Z$, so $Z+c\subset Z$.
Equality and $c=0$ follow from triviality of $\Stab_E(Z)$, so we have proved
both \eqref{eq:fixederror} and $\psi(D(\ol k))\subset Z(\ol k)$.
\hfill$\square$

\section{Descent of the isotrivial coordinate}\label{sec:constant}

We now deduce from Lemma~\ref{lem:interp} a global approximation theorem for an
isotrivial abelian variety $B/K$.
Even after $B$ becomes constant over a finite Galois extension $L/K$, with
model $B_L=(B_0)_L$, the closed subvariety $Y\subset B_L$ need not be constant.
To remove this variation, we pass to an inclusion-minimal hit locus $Y$ and
show that exact local hits force $Y$ to move by a uniform Taylor increment.
After the finite constant extensions permitted in the proof, the
Hilbert-scheme translation orbit of $Y$ descends to the full constant field
$k$. Choosing a constant orbit representative $U\subset B_0$ and taking the
quotient $E=B_0/\Stab_{B_0}(U)$ by its full scheme-theoretic stabilizer, we
obtain a constant target $Z\subset E$ on which the translated local points are
constants.
We then apply Lemma~\ref{lem:interp} to recover all places, use the degree
bound and the uniform finite error group $G$ to descend the approximants back
to $K$, and lift them from the quotient to $B(K)$.

\begin{proposition}\label{prop:constant}
Let $B/K$ be an abelian variety that becomes constant over a finite Galois
extension $L/K$, and let $Y\subset B_L$ be a closed subvariety. Write $L=k(D)$
with full constant field $k=\F_q$ and smooth projective geometrically integral
base curve $D$, and put $k_n=\F_{q^n}$. Let $u\in\wh{B(K)}$ and write $u_w$ for
its local value at a place $w$ of $L$. Suppose that along a divisible sequence
of degrees $n$, there is $\eta>0$ such that
\[
 \#\{P\in D(k_n) : u_{w(P)}\in Y(L_{w(P)})\} \ge \eta q^n,
\]
where $w(P)$ is the closed point of $D$ beneath $P$. Then $u$ lies in the
closure in $\wh{B(K)}$ of the points of $B(K)$ belonging to $Y$ over $L$.
\end{proposition}

\begin{proof}
Fix a constant model $B_L=(B_0)_L$ with $B_0/k$, and call the points
$P\in D(k_n)$ counted in the hypothesis \emph{hits}.
We use only finite constant extensions of $k$ throughout this proof.
Enlarging $k$ by any fixed degree $r$ replaces $L$ by its compositum with the
new constants and $n$ by $n/r$ along a tail of the divisible sequence.
Neither the geometric points counted nor local membership in an existing closed
subvariety changes, and $L/K$ stays Galois.

\smallskip\noindent\textit{A minimal locus.}
Consider all reduced closed subsets of $Y$ over finite constant extensions of
$L$ that capture a positive proportion of hits along some subsequence.
We compare them after base change to $L\ol k$, where they remain reduced since
extensions of finite fields are separable.
By Noetherianity of $Y_{L\ol k}$, this nonempty family has a member minimal
under inclusion.
We pass to a finite constant extension defining that minimal member and to its
witnessing subsequence, replacing $Y$ by it and adjusting $L,k,q,n,\eta$.

Every fixed proper closed subset of this new $Y$ over any further finite
constant extension captures only $o(q^n)$ hits.
Otherwise its reduction would receive a positive proportion along a subsequence
while remaining strictly smaller over $L\ol k$, contradicting minimality.
In particular, $Y$ is irreducible over every finite constant extension of $L$,
as a finite union of proper components could not hold $\eta q^n$ hits.
Since $Y$ is reduced, the hitting local points are schematically dense on $Y$
over $L$.

\smallskip\noindent\textit{Common Taylor increments.}
Let $p=\operatorname{char} k$ and choose a separating variable $t$ for $L/k$.
For each $h\ge 1$, set $R_h=L[T]/(T^{h+1})$ and let $\tau_h:L\to R_h$ be the
unique Taylor homomorphism sending $t\mapsto t+T$ and reducing to the identity
modulo $T$.
This map exists uniquely by separability of $L/k(t)$.
At a place $w$ of $L$ with uniformizer $\varpi\in L$, write
$L_w=k(w)((\varpi))$.
Since $\varpi$ has valuation one, it is also a separating variable, so
$dt/d\varpi\neq 0$.
Hence there is a unique series $V\in T L_w[[T]]$ with invertible linear term
satisfying
\[
 t(\varpi+V) = t(\varpi) + T.
\]
Formal substitution $\varpi\mapsto\varpi+V$ extends $\tau_h$ to $L_w$, and
uniqueness ensures compatibility on $L$.
The elements of $L_w$ fixed by every $\tau_h$ are precisely $k(w)$.
Indeed, for a nonconstant Laurent series in $\varpi$, pick the least $p$-adic
valuation $j$ of a nonzero exponent with nonzero coefficient.
Writing each such exponent as $m p^j$ and expanding
\[
 (\varpi+V)^{mp^j} = (\varpi^{p^j}+V^{p^j})^m
\]
shows that $V^{p^j}$ enters with nonzero coefficient.
Thus the fixed field of all $\tau_h$ in $L$ is exactly $k$.

For each $h\ge 1$, we find a single point $\Delta_h\in B_0(R_h)$ such that
\[
 \tau_h(u_w) - u_w = \Delta_h \qquad\text{for every place }w
\]
(with base change to $L_w[T]/(T^{h+1})$ understood).
Choose $a$ with $p^a>h$ and pick $u'\in B(K)$ representing $u$ modulo $p^a$ in
$\wh{B(K)}$.
At every $w$, the local difference $u_w-u'$ is a $p^a$-multiple in $B_0(L_w)$.
Over $L_w[T]/(T^{h+1})$, multiplication by $p^a$ factors through the $a$-fold
relative Frobenius and kills the kernel of reduction modulo $T$.
We may therefore set $\Delta_h=\tau_h(u')-u'\in B_0(R_h)$.

We deduce that, as closed subschemes over $R_h$,
\begin{equation}\label{eq:taylor-trans}
 \tau_h Y = Y_{R_h} + \Delta_h .
\end{equation}
The translate $\tau_h Y-\Delta_h$ contains the constant extensions of all
hitting local points.
Restricting its equations to $Y_{R_h}$ on affine opens, we see that every
coefficient of $1,T,\ldots,T^h$ vanishes by schematic density of the hits,
giving $Y_{R_h}\subset\tau_h Y-\Delta_h$.
Both closed subschemes are flat over $R_h$ and coincide modulo $T$, so the
kernel of the resulting surjection of structure sheaves vanishes by flatness
and Nakayama's lemma.

\smallskip\noindent\textit{The orbit over the constants.}
Let $W$ be the scheme-theoretic image of
\[
 B_L \longrightarrow \operatorname{Hilb}(B_0)_L, \qquad a\longmapsto [Y+a],
\]
using the projective Hilbert scheme for the fixed Hilbert polynomial of $Y$
\cite[Theorem~5.1]{Nitsure}.
Translations preserve this polynomial by flatness and geometric connectedness
of $B_0$.
Formation of the image commutes with flat base change, so $W$ is geometrically
integral and exhausts the orbit on geometric points by properness.
By \eqref{eq:taylor-trans}, translation by $\Delta_h$ reparametrizes the
source, giving
\[
 \tau_h W = W_{R_h} \qquad (h\ge 1).
\]
Consequently $W$ is defined over $k$.
In a projective embedding of $\operatorname{Hilb}(B_0)$ over $k$, the space of
equations of $W$ in each degree is the kernel of pullback of forms to $B_L$,
which commutes with both base changes to $R_h$ by flatness.
Its reduced row echelon basis stays fixed under $\tau_h$, since projection to
the pivot columns remains an isomorphism over $R_h$.
Every basis coefficient therefore lies in $k$.

Enlarging $k$ if needed, we choose a $k$-point $[U]\in W(k)$, using that a
nonempty finite-type scheme over a finite field has a closed point with finite
residue field.
Let $S=\Stab_{B_0}(U)$ be the full scheme stabilizer of $U$ in $B_0$, allowing
nonreduced $S$.
The orbit morphism $\pi:B_0\to W$ with origin $[U]$ is faithfully flat by
generic flatness and translation over $\ol k$, with fiber relation
$B_0\times S$ via $(a,s)\mapsto(a,a+s)$.
Thus $W$ represents the fppf quotient $E=B_0/S$.
Addition and inversion descend to $E$, making $E$ a projective geometrically
integral group scheme and hence an abelian variety (smoothness follows by
translating the smooth locus).
By faithfully flat descent of its ideal, $U$ descends to a closed subscheme
$Z\subset E$.
Since $\pi^{-1}(\Stab_E(Z))=S$, the stabilizer of $Z$ in $E$ is trivial.

Writing $b\in E(L)$ for the orbit coordinate of $[Y]$, we have
\begin{equation}\label{eq:constant-locus}
 Y = \pi^{-1}(b+Z_L), \qquad \tau_h b = b + \pi(\Delta_h).
\end{equation}
The first equality checks after a faithfully flat extension lifting $b$, and
the second follows from \eqref{eq:taylor-trans}, so no rational lift of $b$ is
needed.
Faithful flatness makes $Z$ reduced, while perfection of $k$ and irreducibility
of $Y$ over all constant extensions make $Z$ geometrically integral.
At every place $w$ of $L$,
\[
 \alpha_w = \pi(u_w) - b
\]
is fixed by $\tau_h$ for every $h\ge 1$ by \eqref{eq:constant-locus}.
Checking in any affine chart of $E$ over $k$ shows that $\alpha_w\in E(k(w))$.

\smallskip\noindent\textit{Recovering all places.}
The local constant points $\alpha_w\in E(k(w))$ define a map
$\psi:D(\ol k)\to E(\ol k)$ via the residue field embedding at each geometric
point.
To verify that $\psi$ is a pointwise limit of $k$-morphisms, we approximate $u$
by points of $B(K)$, apply $\pi$, subtract $b$, and extend the resulting
$L$-points over $D$ by properness.
Reduction at each fixed place eventually stabilizes.
By \eqref{eq:constant-locus}, every hit maps into $Z$.
Each proper geometric closed subset $Z'\subset Z_{\ol k}$ is defined over a
finite constant extension, and its translated preimage $\pi^{-1}(b+Z')$ is
proper in $Y$, capturing $o(q^n)$ hits.
Applying Lemma~\ref{lem:interp}, we obtain $\psi(D(\ol k))\subset Z(\ol k)$.
Since each $\alpha_w$ is already a constant local point, $u_w\in Y(L_w)$ holds
at \emph{every} place $w$ of $L$.

\smallskip\noindent\textit{Descending the approximants.}
For each $\sigma\in\Gal(L/K)$, invariance of $(u_w)$ puts every $u_w$ in
$\sigma Y$ as well.
Schematic density gives $Y\subset\sigma Y$, and applying $\sigma^{-1}$ gives
$Y=\sigma Y$.
Thus $Y$, $S_L$, and $\pi$ descend to $K$.
Write $E_K'$ for the descended quotient over $K$, so $(E_K')_L=E_L$.

The Galois actions on $D$ and $E$ are semilinear over $k$.
For $D$, this action is induced by the action on its function field $L=k(D)$.
For $E$, any $L$-homomorphism between constant abelian varieties is defined
over $k$ by \cite[Corollary~20.4(b)]{MilneAV}.
Directly, its graph on prime-to-$p$ torsion is Zariski dense and defined over
algebraic constants, so it descends to $\ol k$ and then to $k$ by Galois
invariance.
Next, set $\delta_\sigma=\sigma b-b$, which translates $\sigma Z$ onto $Z$.
This transporter is defined over $k$ and has a single geometric point since
$\Stab_E(Z)=0$, so $\delta_\sigma\in E(k)$ and
\[
 \sigma\psi + \delta_\sigma = \psi.
\]
Here conjugation acts on source and target via matching extensions of the
constant-field automorphism, preserving $D(k_n)$ and commuting with $F$.

Take the morphisms $f_n:D\to Z$ and exponents $e_n$ from
Lemma~\ref{lem:interp}.
For each $\sigma\in\Gal(L/K)$, the difference
\[
 h_{n,\sigma} = \sigma f_n + \delta_\sigma - f_n : D\longrightarrow E
\]
is an ordinary $k$-morphism of degree $o(q^n)$, since the coordinate changes
are fixed and the degree of a difference is at most twice the sum of degrees
for a symmetric ample bundle.
By \eqref{eq:finiteerror} and equivariance of $\psi$, the values of
$h_{n,\sigma}$ on $D(k_n)$ lie in a fixed finite subset of $E(\ol k)$.
A fiber therefore has size $\gg q^n$ by the Weil bound, forcing $h_{n,\sigma}$
to be constant for large $n$: otherwise a hyperplane through that value missing
another image point would pull back to a divisor of degree $o(q^n)$ with
$\gg q^n$ points.
By \eqref{eq:fixederror}, $h_{n,\sigma}$ vanishes at a fixed geometric point
for all large $n$, so $h_{n,\sigma}=0$.
Finiteness of $\Gal(L/K)$ makes this hold simultaneously for all $\sigma$.
Consequently,
\[
 y_n = b + F^{n-e_n}f_n \in E_K'(K)
\]
and $y_n\in b+Z(L)$ at the generic point.

At each fixed place $w$, the iterate $F^n$ eventually fixes $\kappa(w)$ and
$f_n$ matches $F^{e_n}\psi$ there.
Postcomposing with $F^{n-e_n}$ yields agreement with $\alpha_w$ modulo the
$q^{n-e_n}$-th power of the maximal ideal in a chart over $k$.
Since $n-e_n\ge n/2\to\infty$, the points $y_n$ converge to $\pi u$ at every
place of $L$, hence over $K$.
By \cite[Corollary~1]{Milne72} or \cite[Proposition~4.1]{PV}, we have
$y_n\to\pi u$ in $\wh{E_K'(K)}$.

\smallskip\noindent\textit{Lifting.}
By Poincar\'e complete reducibility up to isogeny over $K$ and finite
generation, $J=\pi B(K)$ has finite index in $E_K'(K)$.
Thus $y_n$ eventually belongs to $J$ and converges to $\pi u$ in $\wh J$.
For each $m\ge 1$, pick $a_m\in B(K)$ representing $u$ modulo $m$.
For sufficiently large $n$, we have $y_n-\pi a_m\in mJ$, so we lift this
difference to $b_{m,n}\in mB(K)$.
Then $a_m+b_{m,n}\in B(K)$ maps to $y_n\in b+Z(L)$ and hence belongs to $Y(L)$
by \eqref{eq:constant-locus}.
Letting $m$ run through factorials completes the proof.
\end{proof}

\section{The varying factor and simultaneous local tests}\label{sec:mixed}

We now pass from Proposition~\ref{prop:constant} to a general abelian variety
$A/K$.

\begin{theorem}\label{thm:closure}
Let $A$ be an abelian variety over a global function field $K$, let
$X\subset A$ be a closed subscheme, and let $x\in\wh{A(K)}$. Suppose that along
a divisible sequence of degrees, the proportion of geometric points of the base
curve over the corresponding finite fields at which the local value of $x$
belongs to $X$ tends to one. Then $x$ lies in the closure of $X(K)$ in
$\wh{A(K)}$.
\end{theorem}

We identify $\wh{A(K)}$ with $\ol{A(K)}$ via \cite[Proposition~4.1]{PV}.
If $L/K$ is a fixed finite extension of global function fields with
constant-field degree $e$, then replacing $n$ by $n/e$ along a tail gives
another divisible sequence.
Let $q$ be the original constant field size. Since the map of base curves has
bounded geometric fibers and the counting fields do not change, any set of
$o(q^n)$ exceptional geometric points downstairs lifts to $o(q^n)$ exceptional
points upstairs, and likewise a positive proportion upstairs pushes down to a
positive proportion downstairs.
We choose a single positive-proportion component only \emph{after} passing to a
common finite Galois splitting field.

\subsection{Avoidance in specified degrees}\label{subsec:avoidance}

To rule out all varying cosets incompatible with $x$ at once along a divisible
sequence, we need a positive-density set of places in an arithmetic progression
of degrees at which a finite list of nonzero completed points all stay nonzero
locally.

\begin{lemma}\label{lem:avoidance}
Let $V$ be an abelian variety over a global function field $L$ with constant
field $\F_Q$. For any finite list of nonzero elements of $\wh{V(L)}$, there
exist $d\ge 1$ and $\eta>0$ such that at least $\eta Q^n/n$ places of degree
$n$ have all local values of the listed elements nonzero, for every
sufficiently large multiple $n$ of $d$.
\end{lemma}

\begin{proof}
We refine \cite[Proposition~3.1]{Creutz} by building a simultaneous Galois
witness that acts trivially on the algebraic constants.
That geometric condition lets us restrict degrees to multiples of a fixed $d$.

Discard any listed element that is nonzero at every place.
Every remaining element $y$ has infinite order in $\wh{V(L)}$, since torsion in
the completion of a finitely generated abelian group is rational.
For each such $y$, fix a place $w_0$ with $y_{w_0}=0$ and pick a prime $\ell$
(possibly $\ell=p=\operatorname{char} L$) at which the projection of $y$ to the
$\ell$-adic completion has infinite order.
Such a prime exists by finite generation of $V(L)$.

Choose $R_a\in V(L)$ representing $y$ modulo $\ell^a$ and $S_a\in V(L)$ with
$R_{a+1}=R_a+\ell^a S_a$.
At \emph{any} place $w$ with $y_w=0$, we have $y-R_a\in\ell^a\wh{V(L)}$, so
$R_a$ is divisible by $\ell^a$ in $V(L_w)$.
The nonempty finite sets of division points carry transition maps
$z\mapsto\ell z-S_a$.
Compactness supplies compatible points $z_{a,w}\in V(L_w)$ satisfying
\[
 \ell^a z_{a,w} = R_a, \qquad \ell z_{a+1,w} = z_{a,w} + S_a.
\]
Each $z_{a,w}$ is algebraic by finiteness of multiplication and separable over
$L$ by \cite[Lemma~3.1]{PV}.
For every $w$, we identify $L^{\mathrm{sep}}$ with the separable closure of $L$
inside an algebraic closure of $L_w$.

Take one sequence $(z_a)$ from our fixed zero place $w_0$, set
$G_L=\Gal(L^{\mathrm{sep}}/L)$, and define
\[
 T_\ell = \varprojlim_a V[\ell^a](L^{\mathrm{sep}}), \qquad
 c_y(\sigma) = (\sigma z_a - z_a)_a \in T_\ell \quad (\sigma\in G_L).
\]
This continuous cocycle has infinite order in $H^1(G_L,T_\ell)$.
If a positive multiple $b c_y$ were the coboundary of $(t_a)_a\in T_\ell$, then
$b z_a-t_a$ would belong to $V(L)$, making $b R_a$ divisible by $\ell^a$ in
$V(L)$ for all $a$ and contradicting the choice of $\ell$.
At every place $w$ where $y_w=0$, restricting $c_y$ to a decomposition group at
$w$ yields the coboundary of $(z_a-z_{a,w})_a\in T_\ell$.
This holds inside the separable Tate module $T_\ell$ even when $\ell=p$,
without assuming arbitrarily deep separable division of every separable torsion
point.

Let $N_\ell=\ker(G_L\to\operatorname{Aut}(T_\ell))$.
By inflation--restriction and the finiteness of $H^1(G_L/N_\ell,T_\ell)$
\cite[Lemma~3.9]{Creutz}, the restriction of $c_y$ to $N_\ell$ is a nonzero
$G_L$-equivariant homomorphism into $T_\ell$.
Let $G_L^{\mathrm{geom}}\subset G_L$ fix the algebraic constants $\ol{\F}_Q$.
Then $c_y$ remains nonzero on $N_\ell\cap G_L^{\mathrm{geom}}$: otherwise it
would factor through a subgroup of the constant-field Galois group, where
conjugation is trivial, forcing its image into $T_\ell^{G_L}=0$ (which vanishes
by finiteness of rational torsion).

Now set
\[
 N = G_L^{\mathrm{geom}} \cap \bigcap_\ell N_\ell,
\]
intersecting over the finitely many chosen primes $\ell$.
Each restricted homomorphism $c_y|_N:N\to T_\ell$ still has infinite image.
Otherwise $c_y|_N=0$ since $T_\ell$ is torsion free, and the nonzero
homomorphism $c_y|_{N_\ell\cap G_L^{\mathrm{geom}}}$ would factor through a
closed subgroup of the product of the torsion images at the remaining primes
$\ell'\neq\ell$.
Choosing open pro-$\ell'$ subgroups at each $\ell'\neq\ell$ gives an open
subgroup whose finite continuous quotients all have order prime to $\ell$, and
no such group maps nontrivially to $T_\ell$.

We now pass to high finite quotients $T_\ell/\ell^a T_\ell$ so that each kernel
\[
 K_y = \ker\bigl(N\longrightarrow T_\ell/\ell^a T_\ell\bigr)
\]
has index in $N$ exceeding the number of remaining tests $y$.
By counting in a common finite quotient, we find an element $g\in N$ outside
$\bigcup_y K_y$.
We record the torsion actions and cocycle values at these levels inside one
finite Galois quotient of $G_L$, using the semidirect products of the finite
coefficient modules with their automorphism groups.
In this quotient, $g$ and every conjugate act trivially on each finite torsion
module and nontrivially under every cocycle.
At any unramified place in this Frobenius class, a local zero of some $y$ would
make $c_y$ a coboundary on the decomposition group and thus vanish on
Frobenius, a contradiction.
(If no tests remain after the initial discard, we take the trivial quotient.)

Since $g\in G_L^{\mathrm{geom}}$, this Frobenius class is geometric.
Let $d$ be the constant-field degree of the resulting finite Galois cover of
base curves.
For any multiple $n$ of $d$, the chosen deck transformation preserves a fixed
geometric component of the smooth projective covering curve.
Composing $Q^n$-power Frobenius with its inverse defines a descent datum to
$\F_{Q^n}$, as the deck transformation has finite order and commutes with
Frobenius.
By the Weil bound, the twisted curve has
\[
 Q^n + O(Q^{n/2})
\]
rational points over $\F_{Q^n}$, with fixed genus.
Outside the branch locus, their images carry the prescribed Frobenius action
over $\F_{Q^n}$ (up to inverse convention, which equally preserves nonvanishing
of the cocycles).
Discarding smaller degrees removes $O(n Q^{n/2})$ points by the Weil bound.
Using the bounded size of geometric fibers and dividing by $n$ yields at least
$\eta Q^n/n$ avoiding places of degree $n$ for all sufficiently large multiples
$n$ of $d$.
\end{proof}

\subsection{A finite union of products}\label{subsec:productcover}

We call an abelian variety $C/K$ \emph{geometrically traceless} if it admits no
nonzero homomorphism from a constant abelian variety over $\ol K$.
By Poincar\'e complete reducibility, this property passes to quotients.

\begin{lemma}\label{lem:productcover}
Suppose that $B/K$ becomes constant over a finite Galois extension and that
$C/K$ is geometrically traceless. Let $W\subset B\times C$ be a closed subscheme
and let $(u,v)\in\wh{B(K)}\times\wh{C(K)}$. Then there exist a finite Galois
extension $L/K$ splitting $B$ and finitely many products
\[
 Y_i\times(c_i+H_i)\ \subset\ W_L,
 \qquad Y_i\subset B_L,\quad c_i\in C(L),
\]
with $Y_i$ closed and $H_i\subset C_L$ abelian subvarieties, such that every
local value of $(u,v)$ over $L$ lying in $W$ belongs to at least one of these
products.
\end{lemma}

\begin{proof}
Set $P=B\times C$.
We enlarge a finite separable splitting field $L$ of $B$ during the argument
and pass to a common Galois closure at the end.
For any closed subscheme defined over the current field, local membership after
extension is equivalent to membership before extension by faithful flatness.

We first replace each closed subscheme by the reduced closure of its separable
points (compare \cite[proof of Lemma~4.2]{Creutz}).
Directly, a uniformizer in $L$ at $w$ is a $p$-basis of both $L$ and $L_w$, so
$L_w/L$ is separable.
The residue field of the image of any $L_w$-point is therefore separably
generated over $L$.
Its reduced closure has a dense smooth locus and hence dense separable points
by local \'etale coordinates.
Because this closure has dense $L^{\mathrm{sep}}$-points, it is geometrically
reduced.
Enlarging $L$ by a finite separable extension lets us work with geometrically
integral components $U$.

On each component $U$, either some geometric translate of $U$ has Zariski dense
torsion, or we strictly drop the dimension of the locus needed to capture the
local hits in $U$.
We verify this reduction explicitly with both factors present.
Set $L_0=L\ol{\F}_p$.
In the second case, no translate of $U$ has dense torsion even over a larger
algebraically closed field.
Indeed, every torsion point is defined over $\ol L$, so its reduced closure is
defined over $\ol L$.
If it becomes a translate of $U$ after scalar extension, then it is already one
over $\ol L$ by the finite-type transporter scheme.

We apply \cite[Proposition~3.1]{Rossler} over $L_0$ to the finitely generated
subgroup $P(L)$.
We obtain an integer $a\ge 1$ such that $\operatorname{Exc}_a(P,U-R)$ is a
proper closed subscheme of $U-R$ for every $R\in P(L)$.
We pick $R\in P(L)$ representing $(u,v)$ modulo $p^a$ in $\wh{P(L)}$.
At every place $w$ where $(u_w,v_w)\in U(L_w)$, the difference $(u_w,v_w)-R$
lies in $p^a P(L_w)$.
Over a completion of $L_0$ above $w$, this forces
\[
 (u_w,v_w) - R \in \operatorname{Exc}_a(P,U-R)
\]
by \cite[Corollary~5.4]{Creutz} (a direct jet-definition verification is given
in Lemma~\ref{lem:jet-exc} of Appendix~\ref{app:aux}).

We now replace $U$ by the strictly smaller closed subscheme
$R+\operatorname{Exc}_a(P,U-R)$.
Its equations descend to a finite constant extension of $L$, and the inclusion
holds at every prolongation of the places in question.
Repeating by Noetherian induction on dimension leaves finitely many
geometrically integral components $U$, each admitting a geometric translate
with Zariski dense torsion.

Work over $\ol L$ on one such component $U$, and let $H$ be its reduced
connected translation stabilizer in $P_{\ol L}$.
Since $B_{\ol L}$ and $C_{\ol L}$ share no common simple geometric isogeny
factor, every simple isogeny summand of $H$ maps into one factor alone, giving
\[
 H = H_B \times H_C
\]
for abelian subvarieties $H_B\subset B_{\ol L}$ and $H_C\subset C_{\ol L}$.
By \cite[Theorem~3.6(b)]{PinkRossler}, the image of $U$ in
$(B/H_B)\times(C/H_C)$ is a translate of the image of a constant subvariety
under a homomorphism from a constant semiabelian variety.
Its projection to $C/H_C$ is a single point, since both tori and constant
abelian varieties map trivially to the geometrically traceless variety $C/H_C$.
Invariance under $H_C$ then yields
\[
 U = Y \times (c + H_C),
\]
where $Y$ is the reduced projection of $U$ to $B_{\ol L}$.
Since both sides are reduced, this set-theoretic equality is an equality of
subschemes.
By the lemmas following \cite[Proposition~12.1]{MilneAV}, $H_C$ descends to a
finite separable extension of $L$.
We pick $c$ as the projection of a separable point in the smooth locus of $U$,
descend $Y$ as the scheme-theoretic image of $U$ in $B$, and pass to a common
finite Galois extension $L/K$.
\end{proof}

\subsection{Proof of the closure theorem}\label{subsec:closure-proof}

\begin{proof}[Proof of Theorem~\ref{thm:closure}]
We first construct a surjection $\phi:B\times C\to A$ over $K$ with $B$
isotrivial and $C$ geometrically traceless.
If $A_{\ol K}$ admits no nonzero homomorphism from a constant abelian variety,
we set $B=0$ and $C=A$.
Otherwise, pick finitely many homomorphisms from constant abelian varieties over
$\ol K$ to $A_{\ol K}$ whose images have sum of maximal dimension.
Applying separable descent for abelian subvarieties to their graphs
\cite[lemmas following Proposition~12.1]{MilneAV}, we descend them to a common
finite Galois extension $K'/K$.
Let $B$ be the Weil restriction from $K'$ to $K$ of the product of their
sources, so $B_{K'}$ is a product of constant abelian varieties.
Summing the conjugate maps gives a $K$-homomorphism $B\to A$ whose image is
this maximal sum.
Choose a complementary abelian subvariety $C\subset A$ over $K$ by
\cite[Proposition~12.1]{MilneAV}.
By maximality, $C$ is geometrically traceless.

Taking a complement to the reduced identity component of $\ker\phi$ and
inverting the resulting isogeny up to an integer multiple
\cite[\S8 and Proposition~12.1 with its lemmas]{MilneAV}, we obtain a
$K$-homomorphism $\rho:A\to B\times C$ and an integer $m>0$ satisfying
\[
 \phi\circ\rho = [m].
\]
Write $x=a+mz$ with $a\in A(K)$ and $z\in\wh{A(K)}$, and put $(u,v)=\rho z$ and
$W=\phi^{-1}(X-a)\subset B\times C$.
Then $(u,v)$ lies locally in $W$ with the same asymptotic hit proportions as
$x$ on $X$.

Apply Lemma~\ref{lem:productcover} to get a finite Galois extension $L/K$
splitting $B$ and finitely many products $Y_i\times(c_i+H_i)\subset W_L$
covering all local hits of $(u,v)$ in $W$ over $L$.
Write $\pi_i:C_L\to C_L/H_i$ for the quotient maps, and call an index $i$
\emph{good} if
\[
 \pi_i v = \pi_i c_i \quad\text{in }\wh{(C_L/H_i)(L)}.
\]
For every non-good index $i$, the difference $\pi_i v-\pi_i c_i$ is nonzero in
$\wh{(C_L/H_i)(L)}$.
Embedding these quotients into their product and applying
Lemma~\ref{lem:avoidance}, we obtain $d\ge 1$ and $\eta'>0$ such that along our
divisible sequence over $L$ (where $d$ divides all sufficiently late degrees),
a positive proportion of geometric points of the base curve of $L$ avoid every
non-good coset $c_i+H_i$ simultaneously.
Since the proportion of geometric points hitting $W$ tends to one, all but
$o(Q^n)$ of these avoiding points lie in the union of the good products.
The pigeonhole principle yields a single good index $i$ for which $u$ lies
locally in $Y_i$ at a positive proportion of geometric points along a
subsequence.
Proposition~\ref{prop:constant} then approximates $u$ in $\wh{B(K)}$ by points
of $B(K)$ lying in $Y_i(L)$.

For this same good index $i$, consider the homomorphism of finitely generated
abelian groups
\[
 \pi_i : C(K) \longrightarrow (C_L/H_i)(L).
\]
Since $\pi_i v=\pi_i c_i$ in $\wh{(C_L/H_i)(L)}$, the class of $\pi_i c_i$ in
the cokernel of $\pi_i$ vanishes in the profinite completion.
That cokernel is finitely generated and hence residually finite, so
$\pi_i c_i\in\pi_i(C(K))$.
Subtracting a rational lift $c_0\in C(K)$ from $v$ gives an element of
$\wh{\ker(\pi_i)}$ by exactness of profinite completion.
Thus $v$ is approximated in $\wh{C(K)}$ by rational points of $C(K)$ belonging
to $c_i+H_i$.
Pairing our approximations in $B(K)$ and $C(K)$ and applying $a+\phi$ yields a
sequence in $X(K)$ converging to $a+\phi(u,v)=a+mz=x$ in $\wh{A(K)}$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:main} and~\ref{thm:closure} settle Poonen--Voloch
Conjecture~C over global function fields with no hypotheses on isotrivial
factors, cosets, dimension, $p$-primary torsion, or the existence of a
$K$-rational point on the ambient torsor.
Four natural directions remain open, covering residue-field sieving, infinite
constant fields, quantitative density thresholds, and number fields or
semiabelian varieties.

\subsection{Residue-field closure}
Checking membership modulo $v$ keeps strictly less information than checking
exact equations in the completed field $K_v$.
While Lemma~\ref{lem:interp} uses only residue fields, both the
Taylor-increment descent in Proposition~\ref{prop:constant} and the
exceptional-scheme reduction in Lemma~\ref{lem:productcover} rely on exact
local membership in $X(K_v)$.
For constant curves of genus at least two, the residue-field Mordell--Weil
sieve already determines the closure of the reductions of rational points
\cite{Goel}. Following \cite[Remark~3.20]{PV}, we conjecture that
residue-field data suffice in full generality.

\begin{conjecture}[Residue-field Poonen--Voloch conjecture]\label{conj:flat}
Let $A$ be an abelian variety over a global function field $K$, let
$X\subset A$ be a closed subscheme, and choose a smooth projective model
$\mathcal A$ of $A$ with Zariski closure $\mathcal X\subset\mathcal A$ over a
dense open subset $U\subset D$ of good reduction. Write $\Omega=|U|$, and let
$\ol{X(K)}^{\,\mathrm{red}}$ and $\ol{A(K)}^{\,\mathrm{red}}$ denote the
closures of the diagonal reduction images of $X(K)$ and $A(K)$ inside
$\prod_{v\in\Omega}\mathcal A(\kappa(v))$. Then
\[
 \ol{X(K)}^{\,\mathrm{red}}
 = \Bigl(\prod_{v\in\Omega}\mathcal X(\kappa(v))\Bigr)
   \cap \ol{A(K)}^{\,\mathrm{red}} .
\]
\end{conjecture}

\subsection{Infinite constant fields of positive characteristic}
Poonen and Voloch proved their characteristic-zero theorem
\cite[Theorem~A]{PV} over arbitrary constant fields $k$ and posed
\cite[Conjecture~C]{PV} for any finitely generated extension $K/k$ of
transcendence degree one with $k$ algebraically closed in $K$.
In this setting, following \cite[\S1]{PV}, we take the set of all discrete
valuations $v$ of $K$ trivial on $k$, write $K_v$ for the $v$-adic completion,
and endow $A(\A_K)=\prod_v A(K_v)$ with the product of the $v$-adic topologies.
In positive characteristic, both our Frobenius-difference pigeonhole
(Section~\ref{sec:interpolation}) and geometric Chebotarev avoidance
(Lemma~\ref{lem:avoidance}) depend on finiteness of $k=\F_q$.
We expect the closure identity itself to persist without that restriction.

\begin{conjecture}[General function fields in positive characteristic]\label{conj:infconst}
Let $k$ be an arbitrary field of characteristic $p>0$, let $K$ be a finitely
generated extension of $k$ of transcendence degree one with $k$ algebraically
closed in $K$, and let $X\subset A$ be a closed $K$-subscheme of an abelian
variety over $K$. With $A(\A_K)=\prod_v A(K_v)$ endowed with the product of
the $v$-adic topologies over all valuations trivial on $k$, we have
\[
 \ol{X(K)} = X(\A_K)\cap\ol{A(K)} .
\]
\end{conjecture}

\subsection{Sharpness of the density threshold and effectivity}
Theorem~\ref{thm:main} and Corollary~\ref{cor:density} differ sharply from
Proposition~\ref{prop:constant} (Figure~\ref{fig:density}).
For a general nonisotrivial ambient variety, we cannot lower upper Dirichlet
density one to any fixed threshold $\delta<1$, even when $X=\{0\}$ is a single
point.
Following \cite[Remark~3.2]{Creutz}, we take a nonisotrivial elliptic curve
$E/K$ with a point $Q\in E(K)$ of infinite order. For all sufficiently large
primes $\ell\neq p=\operatorname{char}K$, the geometric mod-$\ell$ Galois
group $\Gal(\ol\F_q K(E[\ell])/\ol\F_q K)$ equals $\mathrm{SL}_2(\F_\ell)$.
Put $n!_\ell=n!/\ell^{v_\ell(n!)}$ for the prime-to-$\ell$ part of $n!$, and
let $x\in\wh{E(K)}$ be a cluster point of the multiples $n!_\ell Q$.
Then $x$ is nonzero, while $x_v=0$ at every good place $v$ with
$\ell\nmid\#E(\kappa(v))$.

The Weil pairing shows that Frobenius at a good place $v$ of degree $n$ acts on
$E[\ell]$ with determinant $a=q^n\bmod\ell\in\F_\ell^\times$, placing it in the
determinant coset $C_a=\{M\in\mathrm{GL}_2(\F_\ell):\det M=a\}$ of
$\mathrm{SL}_2(\F_\ell)$.
Elements of $C_1=\mathrm{SL}_2(\F_\ell)$ (of order $\ell(\ell^2-1)$) have
eigenvalue $1$ when their trace is $2$, giving $\ell^2$ elements and fraction
$\ell/(\ell^2-1)$.
When $a\neq 1$, the elements of $C_a$ with eigenvalue $1$ form the conjugacy
class of $\operatorname{diag}(1,a)$, of size $\ell(\ell+1)$ and fraction
$1/(\ell-1)$.
Geometric Chebotarev therefore gives $x_v=0$ on at least $1-1/(\ell-1)+o(1)$ of
degree-$n$ places for large $n$ (and at least $1-\ell/(\ell^2-1)+o(1)$ along
divisible sequences, where $\ell-1\mid n$ forces $q^n\equiv 1\pmod\ell$), so
the lower Dirichlet density is at least $1-1/(\ell-1)$.
Letting $\ell\to\infty$ rules out any fixed threshold $\delta<1$, whereas on a
positive-dimensional constant abelian variety $A_0/\F_q$, every prime
$\ell\neq p$ divides $\#A_0(\F_{q^n})$ once $n$ is divisible by the
field-of-definition degree of $A_0[\ell]$.

\begin{openquestion}[Effective parameters $(c,d)$ in the density dichotomy]\label{oq:effective}
Our proof of Theorem~\ref{thm:main} extracts the constants $c>0$ and $d\ge 1$
in \eqref{eq:many} non-effectively via compactness and Noetherian induction.
Moreover, $d$ cannot be bounded uniformly in $x$ from a fixed congruence
condition on $x$ alone: for an odd prime $\ell\neq p$, on a constant elliptic
curve $E/\F_q$ with $E[\ell]\subset E(\F_q)$, $K=\F_q(E)$, $X=\{P\}$ the
generic point, and $u$ the $\ell$-adic component of $P$ in $\wh{E(K)}$, the
points $x_r=P+\ell^r u$ satisfy $x_r\notin\ol{X(K)}$ and
$x_r\not\equiv 0\pmod{\ell}$, yet agree with $P$ locally at every degree-$n$
place whenever $v_\ell(n)$ is bounded and $r$ is sufficiently large, forcing
$d\to\infty$ as $r\to\infty$.
Given an explicit separation modulus certifying $x\notin\ol{X(K)}$ (for
instance, a finite set of places and congruence level separating $x$ from
$X(K)$ in $\wh{A(K)}$), do $c$ and $d$ admit explicit effective bounds in terms
of that separation datum and the geometric invariants of $(K,A,X)$?
\end{openquestion}

\subsection{Number fields and semiabelian torsors}
Over number fields, the original questions of Scharaschkin~\cite{Sch99},
Skorobogatov~\cite{Sko01}, and Stoll~\cite[Question~3.12]{Sto07} remain open.
Neither characteristic-$p$ Frobenius interpolation nor the jet-based
exceptional schemes of \cite{Rossler} have direct archimedean analogues.
Over global function fields, when we replace the proper ambient abelian variety
$A$ by a semiabelian variety $G$ with a nontrivial toric part and equip
$G(\A_K)$ with its restricted-product topology, we lose the compactness and
finite-generation inputs used above.
Here $G(K)$ need not be finitely generated (as $\mathbb G_m(K)=K^\times$ has
infinite rank), $G(\A_K)$ is not compact, and $\varprojlim_m G(K)/mG(K)$ need
not agree with the profinite completion or with $\ol{G(K)}$, even though
\cite{PinkRossler} already covers semiabelian varieties.

\begin{openquestion}[Number fields and semiabelian extensions]\label{oq:nf-semiab}
Over a number field $K$, does
\[
 X(\A_K)_\bullet^{\Br X} = \ol{X(K)}
\]
hold for every closed subscheme $X$ of a torsor under an abelian variety (where
the bullet denotes connected components at archimedean places)?
Over a global function field $K$, equipping $G(\A_K)$ with the restricted
product topology for a semiabelian variety $G/K$, does $\ol{X(K)} =
X(\A_K)\cap\ol{G(K)}$ hold for every closed subvariety $X\subset G$?
\end{openquestion}

\newpage
\appendix

\section{Auxiliary geometric verifications}\label{app:aux}

We collect three self-contained technical verifications deferred from
Sections~\ref{sec:intro}, \ref{sec:interpolation}, and~\ref{sec:mixed}.

\subsection{Continuity of the Brauer pairing on singular subschemes}

\begin{lemma}\label{lem:br-cont}
Let $T$ be a torsor under an abelian variety $A/K$ and let $X\subset T$ be a
closed subscheme. For every $\alpha\in\Br X$, the evaluation map
\[
 X(\A_K)\longrightarrow \Q/\Z, \qquad
 (x_v)\longmapsto \sum_v \operatorname{inv}_v(\alpha(x_v))
\]
is well defined and continuous in the product topology.
\end{lemma}

\begin{proof}
The ambient torsor $T$ is projective: over a finite Galois splitting field we
pick an ample line bundle and descend the tensor product of its Galois
conjugates.
Hence $X$ is projective, and every torsion class $\alpha\in\Br X$ is
represented by an Azumaya algebra $\mathcal A$ on $X$
\cite[Theorem~1.1]{Gabber}.
Spreading out over a proper model of $X$, we see that $\mathcal A$ extends over
$\mathcal O_v$ away from a finite set $S$ of places of $K$.
At every $v\notin S$, evaluation vanishes identically since $\Br(\mathcal
O_v)=0$, so the sum is finite and depends only on the coordinates in $S$.

At each place $v\in S$ and each point $y\in X(K_v)$, we tensor $\mathcal A$
with the opposite of its fiber $\mathcal A_y\in\Br(K_v)$.
The resulting Azumaya algebra splits at $y$, so the smooth scheme of local
matrix trivializations over $X_{K_v}$ has a $K_v$-point above $y$.
By the local implicit function theorem, this trivialization scheme has points
above a $v$-adic neighborhood of $y$ in $X(K_v)$, on which $\alpha$ takes the
constant value $\alpha(y)$.
Thus each local evaluation map is locally constant, proving continuity.
\end{proof}

\subsection{Generic invertibility of the difference map and exponent selection}

\begin{lemma}\label{lem:diff-exp}
Let $k=\F_q$, let $E/k$ be an abelian variety, and let $Z\subset E$ be a
geometrically integral closed subvariety of positive dimension with trivial
scheme-theoretic translation stabilizer. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item For some integer $m\ge 2$, the difference morphism
\[
 \delta:Z^m\longrightarrow E^{m-1}, \qquad
 (z_1,\ldots,z_m)\longmapsto (z_2-z_1,\ldots,z_m-z_1)
\]
is an isomorphism over a nonempty open subset $W^0$ of its reduced image $W$.
\item For every $N\ge m$, there exist exponents $0\le a_1<\cdots<a_N$ such that
every increasing $m$-subtuple satisfies
\[
 (F^{a_{i_1}}z,\ldots,F^{a_{i_m}}z)\in\delta^{-1}(W^0)
 \qquad\text{for generic }z\in Z,
\]
and the union of the exceptional loci over all increasing $m$-subtuples is a
fixed proper closed subset of $Z_{\ol k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, work over $\ol k$.
The scheme-theoretic fiber of $\delta$ over the differences of
$(z_1,\ldots,z_m)$ is isomorphic to
\[
 F(z_1,\ldots,z_m) = \bigcap_{i=1}^m (Z-z_i),
\]
parametrizing common translations sending each $z_i$ into $Z$.
Intersecting over \emph{all} geometric points $z_i\in Z(\ol k)$ yields the full
scheme stabilizer $\Stab_E(Z)$: any translation over a test scheme carrying all
these constant sections into $Z$ carries all of $Z$ into $Z$, since the
sections remain schematically dense after base change (as we verify on affine
opens by expanding functions in linearly independent coefficients over $\ol k$).
Since the translate and $Z$ are flat families with the same Hilbert polynomial
on every geometric fiber, inclusion forces equality; by flatness and Nakayama's
lemma, the kernel of the surjection on structure sheaves vanishes.
We test this directly on the intersection scheme itself.
Noetherianity then supplies a finite tuple $(z_1,\ldots,z_m)$ whose fiber
$F(z_1,\ldots,z_m)$ is a single reduced point.
By properness, $\delta$ is finite near that fiber.
Shrinking around its image in $W$, we find that the unit map
\[
 \mathcal O_W\longrightarrow \delta_*\mathcal O_{Z^m}
\]
is surjective by Nakayama's lemma and injective by dominance and reducedness of
$W$.
Taking the isomorphism locus over $k$ produces the nonempty open $W^0\subset W$.

For \textup{(ii)}, our proof allows $Z$ to be singular.
In the function field $M=k(Z)$, we first check that any finite list of elements
independent over $k$ remains independent over $M^{q^a}$ for all sufficiently
large $a$.
Their ranks over the decreasing chain of subfields $M^{q^a}$ stabilize, so a
basis sublist at stabilization remains a basis, forcing the unique expansion
coefficients of the remaining elements into
\[
 \bigcap_{a\ge 1} M^{q^a} = k.
\]
Every divisorial valuation on a normal projective model of $Z$ vanishes on any
nonzero element of this intersection.
Such an element is therefore constant, and $k$ is algebraically closed in $M$.

Now choose a dense affine open $U\subset Z$ over $k$ and pick a nonzero regular
function on $U^m$ vanishing outside $\delta^{-1}(W^0)$.
We expand it as a sum of tensors with $k$-linearly independent last factors,
keep the nonzero coefficient functions on $U^{m-1}$, and repeat recursively down
to arity one.
We then append exponents $a_1<a_2<\cdots<a_N$ one by one, requiring
nonvanishing at the generic point of $Z$ for all retained functions evaluated
on all increasing subtuples of matching arity.
For a candidate last exponent $a$, each condition has the form
\[
 \sum_j c_j g_j^{q^a} \neq 0 \qquad\text{in }M,
\]
where the $c_j$ are earlier evaluations (not all zero) and the $g_j$ are
independent over $k$.
Writing the $c_j$ in a $k$-basis of their span converts the coefficients of
those basis vectors into $q^a$-th powers of nonzero $k$-linear combinations of
the $g_j$.
By our subfield observation, these cannot vanish together for large $a$, and
only finitely many conditions occur at each step.
For a fixed list $(a_1,\ldots,a_N)$, the union of the exceptional loci over all
increasing $m$-subtuples is a fixed proper closed subset of $Z_{\ol k}$.
\end{proof}

\subsection{Direct jet-scheme verification of the exceptional-locus inclusion}

\begin{lemma}\label{lem:jet-exc}
In the setting of Lemma~\ref{lem:productcover}, let $L_0=L\ol{\F}_p$, let
$U\subset P_L$ be a closed subvariety, let $R\in P(L)$, and let $a\ge 1$.
At any place $w$ of $L$ where $(u_w,v_w)\in U(L_w)$ and
$(u_w,v_w)-R\in p^a P(L_w)$, the difference $(u_w,v_w)-R$ lies in the
exceptional scheme $\operatorname{Exc}_a(P,U_{L_0}-R)$ over a completion of
$L_0$ above $w$.
\end{lemma}

\begin{proof}
We verify this directly from the jet definition
\cite[Definition~2.2 and \S3.1]{Rossler}.
Pick a uniformizer $t\in L_0$ for the completion $\ol{\F}_p((t))$ above $w$;
then $t$ is a separating parameter.
The two maps from $L_0$ given by inclusion $L_0\hookrightarrow\ol{\F}_p((t))$
and Laurent substitution $t\mapsto t+T\pmod{T^{a+1}}$ identify the order-$a$
neighborhood of the generic diagonal (after scalar extension on the first
factor) with $\ol{\F}_p((t))[T]/(T^{a+1})$, since the difference of the two
parameters generates the diagonal ideal there.
Evaluating on the point $(u_w,v_w)-R\in (U_{L_0}-R)(\ol{\F}_p((t)))$ produces
its order-$a$ jet, while evaluating on a $p^a$-division point shows that this
jet is a $p^a$-multiple in the ambient jet group.
Projecting to order zero yields
$(u_w,v_w)-R\in\operatorname{Exc}_a(P,U_{L_0}-R)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}